\documentclass[11pt,twoside,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,amsthm,mathtools}
\usepackage{anysize,mathrsfs,txfonts,latexsym,indentfirst}
\usepackage{color,booktabs,graphicx}
\usepackage[expansion=false]{microtype}
\usepackage[unicode,hyperfootnotes=false]{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
linktoc=all,pdfauthor={Ziming Wang},pdftitle={Sharp L\unichar{7510}--L\unichar{178} Fourier restriction estimates for smooth surfaces of finite type in \unichar{8477}\unichar{179}}}
\allowdisplaybreaks
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\,d}
\newcommand{\la}{\lesssim}
\newcommand{\ph}{\phi}
\newcommand{\T}{\mathcal T}
\newcommand{\N}{\mathcal N}
\DeclareMathOperator{\ord}{ord}

\begin{document}
\title{\bfseries\Large Sharp $L^p$--$L^2$ Fourier restriction estimates
\mbox{for smooth surfaces of finite type in $\R^3$}%
\footnotetext{\hspace{-0.35cm}2020 \textit{Mathematics Subject Classification}. Primary 42B10. Secondary 42B20.\endgraf
\textit{Key words and phrases.} Fourier restriction, finite type surfaces, Newton polyhedra, flat perturbations, endpoint estimates.}}
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\maketitle
\vspace{-0.8cm}
\begin{center}
\begin{minipage}{13cm}
\small\textbf{Abstract}\quad
We remove Condition~(R) from the local Fourier restriction theorem of Ikromov and M\"uller
\cite[p.~10, Theorem~1.7]{IM1} for smooth surfaces of finite type in $\R^3$. For a smooth density
positive at the base point, the $L^p(\R^3)\to L^2$ restriction estimate holds
if and only if $p'\ge2(1+h^r)$, where $h^r$ is the restriction height. This settles M\"uller's
question \cite[Section~6, Problem~8]{problem} on flat perturbations of $(y-u^m)^n$, including the endpoint.
\end{minipage}
\end{center}

\tableofcontents

\section{Introduction}\label{intro}
\subsection{Background and motivation}
Let $S\subset\R^3$ be the graph of a smooth real function $\ph(u,y)$ on a neighborhood $U$ of zero,
with $\ph(0)=0$ and $\nabla\ph(0)=0$. We assume that $S$ is of finite type at the origin, so some
higher derivative of $\ph$ there is nonzero.
Let $d\sigma$ denote surface measure. For $0\le\rho\in C_c^\infty(S)$, we ask for which $p$ the estimate
\begin{equation}\label{restriction}
\left(\int_S|\widehat F|^2\rho\dd\sigma\right)^{1/2}
\le C_{p,\rho}\norm F_{L^p(\R^3)},\quad F\in\mathcal S(\R^3),
\end{equation}
holds. When $\rho(0)>0$, Ikromov and M\"uller showed that $p'\ge2(1+h^r)$ is necessary, where $h^r$ is the
restriction height \cite[Theorem 1.8]{IM1}. They proved the endpoint in adapted linear coordinates
\cite[Theorem 1.7]{adaptrest} and, in the remaining case, under Condition~(R)
\cite[Theorem 1.7]{IM1}, \cite{IM2,book}. We prove the endpoint without this condition.

Condition~(R), stated precisely before Theorem~\ref{main}, requires certain formal roots to persist
with their multiplicities after a flat correction. It holds for real analytic phases.
To see what can go wrong in the smooth case, let $e(u)=\exp(-1/u^2)$ for $u\ne0$ and $e(0)=0$.
The phases $(y-u^2)^2$ and $(y-u^2)^2+e(u)$ have the same Taylor series, yet the second is
strictly positive for $u\ne0$ \cite[p.~333]{survey}, \cite[p.~149]{Seeger}.
In this example both the Gaussian curvature and the density
$|\det D^2\ph|^{1/4+\varepsilon}$ in Li's restriction theorem \cite[Theorem 1.2]{Li} vanish at zero.
For flat perturbations of the hyperbolic paraboloid and related estimates, see \cite{BMV,CS}.

For integers $m,n\ge2$, M\"uller \cite[Section~6, Problem~8]{problem} asked whether the sharp range
for $(y-u^m)^n$ persists under every smooth perturbation flat at zero. For the more general family in
Corollary~\ref{model}, Li, Wang and Wang \cite[Theorems 1.1--1.3 and Corollary 1.1]{LWW} proved the sharp
necessary condition and sufficiency for all $p$ strictly below the endpoint.

\subsection{Main results}
For a finite-type germ $G$ with Taylor coefficients $G_{ij}$, write
$$
\begin{aligned}
\T(G)&=\{(i,j):G_{ij}\ne0\},\quad
\N(G)=\operatorname{conv}\left(\T(G)+[0,\infty)^2\right),\\
d(G)&=\min\{r:(r,r)\in\N(G)\},\quad H=h(\ph)=\sup_{\kappa} d(\ph\circ\kappa),
\end{aligned}
$$
where $\kappa$ ranges over smooth changes of coordinates fixing zero. The smallest face containing
$(d(G),d(G))$ is the principal face of $G$. Coordinates attaining $H$ are called adapted.
Such coordinates exist by \cite[Theorem 5.1]{adapt}. See also \cite[Theorem 1.2]{Greenblatt}.

If some linear coordinates are adapted, set $h^r=H$. Otherwise maximize $d=d(\ph)$ over linear changes.
Up to interchanging the variables, the principal face is a compact edge on $i+mj=(1+m)d$,
and a principal root jet $\psi$ gives adapted coordinates $(u,v)$
\cite[Theorem 5.1 and Corollary 5.2]{adapt}, \cite[Sections 1--2]{IM1}. Thus
$$
v=y-\psi(u),\quad \psi(u)=c_*u^m+O(u^{m+1}),\quad c_*\ne0,\quad m\in\Z,\quad m\ge2.
$$
The term $z\psi(u)$ in $xu+zy=xu+zv+z\psi(u)$ accounts for $m$ in the restriction height. With
$$
F(u,v)=\ph(u,\psi(u)+v),\quad n_b=\min_{(i,j)\in\T(F)}(i+bj)\quad (b\ge m),
$$
the formula of Ikromov and M\"uller \cite[(1.11) and Remark 1.3]{IM1} reads
\begin{equation}\label{height}
1+h^r=\sup_{m\le b<\infty}\frac{1+m+n_b}{1+b}.
\end{equation}
Indeed, the shear $y=v+c_*u^m$ preserves $(1,m)$-homogeneity and is invertible.
Higher terms have larger weight, so $n_m=(1+m)d$.
Each compact edge with normal $(1,b)$, $b>m$, contributes the quotient in \eqref{height}.
While a vertex $(J,K)$ minimizes $i+bj$, the quotient equals
$K+(1+m+J-K)/(1+b)$ and is monotone. The limit at infinity is the least vertical exponent.
Since $H=\sup_{b\ge m}n_b/(1+b)$ in adapted coordinates (Section~\ref{geometry}), $Q=2(1+h^r)$ satisfies
\begin{equation}\label{scale}
Q/2\ge d+1,\quad Q/2\ge H,\quad
(1+b)/2-(1+m+n_b)/Q\ge0\quad(b\ge m).
\end{equation}

\noindent\textbf{Condition (R) of Ikromov and M\"uller} \cite[pp.~9--10]{IM1}.
In the case where no linear coordinates are adapted, fix the principal root jet $\psi$ above.
On either half-axis, a function is fractionally smooth in $u$ if it becomes smooth across $t=0$
after the substitution $u=\sigma t^q$, where $\sigma=\pm1$, $t>0$ and $q$ is a positive integer.
For a function of $(u,y)$ the smoothness is joint in $(t,y)$. A function is flat at zero if
it vanishes there to every order.

Let $f$ be real and fractionally smooth, and write $g(t)=f(\sigma t^q)$. If $\psi$ is a polynomial
of degree $D$, require $\ord_t(g(t)-\psi(\sigma t^q))>qD$, with order $+\infty$ for a flat
difference. Otherwise require $g(t)-\psi(\sigma t^q)$ to be flat. Set
$G(t,w)=\ph(\sigma t^q,g(t)+w)$ and let $M=\min\{j:(i,j)\in\T(G)\}$, the least power of $w$
in the Taylor series of $G$. Condition~(R) requires that for every such $f$ on each half-axis
there exist a real fractionally smooth $\widetilde f$ and a fractionally smooth $\widetilde\ph$
such that, locally on that side,
$$
\ph(u,y)=(y-\widetilde f(u))^M\widetilde\ph(u,y),\quad
\widetilde f(u)-f(u)=O(|u|^N)\quad\text{for every }N\ge1.
$$
For $\ph(u,y)=(y-u^2)^2+e(u)$, taking $f(u)=\psi(u)=u^2$ gives $G(t,w)=w^2+e(\sigma t)$
for $q=1$. Thus $M=2$, but no real root $\widetilde f$ exists for $u\ne0$.
Our main theorem includes such phases.

\begin{theorem}\label{main}
For every smooth finite-type graph as above there is a neighborhood of the origin on $S$ on which
\eqref{restriction} holds for every such $\rho$ and every $1\le p\le\infty$ with
$$
p'\ge 2(1+h^r).
$$
If $\rho(0)>0$, this condition is necessary. In particular no factorization assumption on the smooth germ is
required.
\end{theorem}

For the following family we can compute the critical extension exponent $q=p'$ explicitly.
\begin{corollary}\label{model}
Let $m,n\ge2$ and $0\le k<n$ be integers. Suppose $a(0,0)\ne0$, $\psi_0(u)=c u^m+O(u^{m+1})$ with $c\ne0$, and
$a,\psi_0,R$ are real and smooth with $R$ flat at the origin. For
$$
\ph(u,y)=u^k a(u,y)(y-\psi_0(u))^n+R(u,y)
$$
the sharp local $L^2$ extension range is
$$
q\ge\max\{2+2(k+mn)/(m+1),\,2n\}.
$$
\end{corollary}
Taking $k=0$, $a=1$ and $\psi_0(u)=u^m$ answers M\"uller's Problem~8. For either $(y-u^2)^2$ or
$(y-u^2)^2+e(u)$, the patch $|u|\le r$, $|y-u^2|\le r^2$ has parameter area $4r^3$ and lies in a box
of dimensions $O(r)\times O(r^2)\times O(r^4)$. Testing on this patch gives $q\ge2(1+2+4)/3=14/3$,
and Corollary~\ref{model} gives the estimate at $q=14/3$.

Write $q_k$ for the lower endpoint in Corollary~\ref{model}. Near the root, rescaling $|u|\sim r$
as in \cite[Section 5]{LWW} gives the factor
$$
r^{\theta(q)},\quad \theta(q)=\frac{1+m}2-\frac{1+m+k+mn}{q},\quad \theta(q_k)\ge0.
$$
The square function estimate \eqref{LP} sums the pieces even when $\theta(q_k)=0$.
The strip estimates in \cite[Propositions 2.1 and 3.1]{LWW} require $q>2n$ for $n\ge3$
and $q>14/3$ for $n=2$. They therefore suffice for $n\ge3$ with $n<m+1+k$, and for $n=2$
with $(m,k)\ne(2,0)$. It remains to prove the strip estimates at $q=2n$ and $q=14/3$,
respectively.

We refine the arguments of \cite[Sections 2--3]{LWW}. In the first case, pairing transverse shells
of widths $\delta\le\Delta$ gives a gain $(\delta/\Delta)^\varepsilon$. In the second, we group pairs
by their horizontal and slope differences.

In the absence of adapted linear coordinates, failure of Condition~(R) gives a formal multiple root
on one side. This root controls stationarity on both sides. Suppose the adapted principal face
is a compact edge with face polynomial $P$. At a real stationary point $c$ with $P(c)\ne0$,
the order $B=\ord_c(P-P(c))$ satisfies $2B\le Q$ when $Q<12$. For $Q\ge12$ we use a space
curve estimate.

\subsection{Organization}
Section~\ref{geometry} treats necessity and formal roots. Sections~\ref{sec:endpoints} and~\ref{outer}
give the strip estimates and the initial annulus estimate. Sections~\ref{three} and~\ref{finite}
complete the proof for $d\ge2$.

\subsection{Notation}
We use the following notation throughout the paper.
\begin{itemize}
\item For $X=(x,z,t)\in\R^3$ we use the Fourier transform $\widehat F(\xi)=\int_{\R^3}e^{-iX\cdot\xi}F(X)\dd X$. We write $p'$ for the conjugate exponent of $p$, with $1/\infty=0$.
\item For a bounded measurable set $D\subset\R^2$ and a smooth real phase $P$, we write $E_{P,D}f(x,z,t)=\int_D e^{i(xu+zy+tP(u,y))}f(u,y)\dd u\dd y$. We use Lebesgue measure for both norms in the extension estimates.
\item We denote the indicator of $D$ by $\ind_D$ and the order of vanishing at $c$ by $\ord_c$, allowing the value $+\infty$.
\item We write $A\la B$ if $A\le CB$ and $A\sim B$ if $A\la B$ and $B\la A$. The constants may depend on the germ, the fixed patches and the exponents, but are independent of the small scales.
\end{itemize}

\section{Duality and the geometry of formal roots}\label{geometry}

\subsection{Duality and the necessary exponent}
The case of adapted linear coordinates follows from \cite[Theorem 1.7]{adaptrest}. On a bounded patch $U$, let
$R$ denote restriction in graph coordinates. Set
$$
w=\rho(u,y,\ph(u,y))\sqrt{1+|\nabla\ph|^2},\quad
R^*h=E_{\ph,U}(wh),\quad
\norm{wh}_2\le\norm w_\infty^{1/2}\norm h_{L^2(w)}.
$$
Conversely, if $w\ge c_0>0$ on $U_0\subset U$ and $f$ is supported in $U_0$, then
$$
h|_{U_0}=f/w,\quad R^*h=E_{\ph,U}f,\quad
\norm h_{L^2(w)}^2=\int_{U_0}|f|^2/w\le c_0^{-1}\norm f_2^2 ,
$$
with $h=0$ outside $U_0$. This gives the unweighted bound by duality for $1<p<\infty$. At $p=1$ use
$\norm{E_{\ph,U}f}_\infty\le|U|^{1/2}\norm f_2$. At $p=\infty$ let $A=E_{\ph,U}f$, smooth by boundedness of
the patch. For $0\le\chi_R\le1$ smooth, compactly supported and equal to one on $|X|\le R$, test
\eqref{restriction} against $h$ with $F=\chi_R A/(|A|^2+\varepsilon^2)^{1/2}$. Then
$$
\int \chi_R\frac{|A|^2}{(|A|^2+\varepsilon^2)^{1/2}}\,dX
\le C_{\rho} c_0^{-1/2}\norm f_2 .
$$
Monotone convergence as $\varepsilon\downarrow0$ and then exhaustion by balls give the $L^1$ bound.

To recover \cite[Theorem 1.8]{IM1} when no linear coordinates are adapted, fix $b\ge m$ finite and set, for
small $\lambda>0$,
$$
\begin{aligned}
D_\lambda&=\{|u|\le\lambda,\ |y-\psi(u)|\le\lambda^b\}\subset U_0,\\
\mathcal B_\lambda&=\{|x|\le c\lambda^{-1},\quad
|z|\le c\lambda^{-m},\ |t|\le c\lambda^{-n_b}\}.
\end{aligned}
$$
Taylor expansion of $F(u,v)$ to ordinary order $L>n_b$ gives on $D_\lambda$
$$
|y|\la\lambda^m,\quad
|\ph|\la_b \sum_{\substack{(i,j)\in\T(F)\\i+j\le L}}\lambda^{i+bj}
+\lambda^{L+1}\la_b\lambda^{n_b}.
$$
Choose $c=c(b)>0$ so $|xu+zy+t\ph|\le\pi/3$ on the product. Since $\Re
E_{\ph,U}\ind_{D_\lambda}\ge|D_\lambda|/2$ on $\mathcal B_\lambda$,
$$
\begin{aligned}
\lambda^{1+b-(1+m+n_b)/p'}
&\la_b |D_\lambda|\,|\mathcal B_\lambda|^{1/p'}\\
&\le 2\norm{E_{\ph,U}\ind_{D_\lambda}}_{p'}
\la \norm{\ind_{D_\lambda}}_2=2\lambda^{(1+b)/2}.
\end{aligned}
$$
Letting $\lambda\downarrow0$ for each $b$ gives $p'\ge2(1+m+n_b)/(1+b)$, hence $p'\ge Q$ by \eqref{height}.
For sufficiency we need only $L^2\to L^Q$, by interpolation with $L^\infty$. Invertible ambient affine changes
cost fixed constants. All nonlinear changes below retain the original linear phase.

\begin{proof}[Proof of Corollary~\ref{model}]
The initial polynomial and its distance are
$$
a(0,0)u^k(y-cu^m)^n,\quad
d=\frac{k+mn}{m+1},\quad
d-\frac{k+n}{2}=\frac{(m-1)(n-k)}{2(m+1)}>0,\quad d<n.
$$
If $y$ involves both new coordinates after a linear change, the lowest homogeneous term $a(0,0)u^k y^n$ has
minimum exponent at most $k$ in each variable. Its segment contains the midpoint, giving distance at most
$(k+n)/2$. Otherwise the support contains $(k,n),(k+mn,0)$ up to interchange, giving distance at most $d$. The
shear by $\psi_0$ gives the adapted quadrant at $(k,n)$ by the unbounded face criterion \cite{adapt}.

For any such principal jet the lowest ordinary term after shearing is $a(0,0)u^kv^n$. Hence
$$
n_b\le k+bn,\quad
\frac{1+m+n_b}{1+b}\le n+\frac{1+m+k-n}{1+b}
\le\max\{1+d,n\}.
$$
This proves sufficiency by Theorem~\ref{main}. Conversely take $\psi_0$ in $D_\lambda$. For fixed $b$ and
integer $L>k+bn$, flatness gives
$$
\sup_{D_\lambda}|\ph|\la_b\lambda^{k+bn}+\lambda^L,
\quad q\ge\frac{2(1+m+k+bn)}{1+b}.
$$
Take $b=m$ and $b\to\infty$ as in \cite[Section 5.6]{LWW}.
\end{proof}

\subsection{Reduction to a formal multiple root}
Fix a principal root jet in the absence of adapted linear coordinates. On either half-axis write $u=\sigma
t^q$, where $\sigma=\pm1$, $t>0$ and $q$ is a positive integer. A fractionally smooth real function $f$ there
has the form $f(\sigma t^q)=g(t)$ for a real function $g$ smooth across zero. Consider the following property
of $\ph$:
\begin{equation}\label{witness}
\begin{gathered}
\text{For some }\sigma,q,g,\quad \ord_t(g(t)-\psi(\sigma t^q))>qm,\\
\ph(\sigma t^q,g(t))\quad\text{and}\quad \partial_y\ph(\sigma t^q,g(t))
\quad\text{are both flat at zero.}
\end{gathered}
\end{equation}
We count a flat difference as having infinite order. Property \eqref{witness} requires a formal multiple root
on just one side. It allows exact multiple roots as well.

\begin{lemma}\label{lift}
If \eqref{witness} fails, the phase satisfies Condition~(R) of \cite[p.~10]{IM1}.
\end{lemma}
\begin{proof}
In (R) one considers each fractionally smooth $f$ agreeing with the principal jet to higher order. For a
polynomial jet the first differing exponent must exceed its degree, and for a nonpolynomial jet the difference
must be flat. In either case $\ord_t(g-\psi(\sigma t^q))>qm$.

Fix such $f$ and set $G(t,w)=\ph(\sigma t^q,g(t)+w)$. The substitution $u=\sigma t^q$ is injective on formal
series, and translation by $g(t)$ is invertible since $g(0)=0$. Hence $\T(G)\ne\varnothing$. The exponent
required by (R) is
$$
M=\min_{(i,j)\in\T(G)}j
=\min\{k\ge0:\partial_w^kG(\cdot,0)\ \text{is not flat}\},
$$
since replacing $(i,j)$ by $(i/q,j)$, adding quadrants and taking convex hulls preserve the minimum. If $M=0$
keep $f$ unchanged. If $M\ge2$, then \eqref{witness} holds. For $M=1$, write $G_w(t,0)=t^L b(t)$ with $L\ge0$
and $b(0)\ne0$. Taylor expansion in $w$ yields
$$
\begin{aligned}
t^{-2L-1}G(t,t^{L+1}W)&=r(t)+b(t)W+tW^2 C(t,W),\\
r(t)&=t^{-2L-1}G(t,0),\\
C(t,W)&=\int_0^1(1-s)G_{ww}(t,st^{L+1}W)\,ds .
\end{aligned}
$$
For $j\ge0$, division of the flat $G(t,0)$ by $t^{2L+1}$ gives
$$
r^{(j)}(t)=\frac1{(2L)!}\int_0^1(1-s)^{2L}s^j
\partial_t^{2L+1+j}G(st,0)\dd s,\quad r^{(j)}(0)=0 .
$$
The implicit function theorem at $(0,0)$ gives a real zero $W(t)$, since the $W$ derivative there is $b(0)$.
Thus $W(t)=-r(t)/(b(t)+tW(t)C(t,W(t)))$. The denominator stays away from zero, so $W$ is flat. Set $\widetilde
f(\sigma t^q)=g(t)+t^{L+1}W(t)$. Then $\ph(u,\widetilde f(u))=0$, and $\widetilde f-f=O(t^{qA})=O(|u|^A)$ for
every positive integer $A$. Finally,
$$
\ph(u,y)=(y-\widetilde f(u))
\int_0^1\partial_y\ph(u,\widetilde f(u)+s(y-\widetilde f(u)))\,ds .
$$
The integral is smooth in $(t,y)$ by differentiation under the integral. This proves (R) on either half-axis
for every branch in its definition.
\end{proof}

By \cite[Theorem 1.7]{IM1}, completed in \cite{IM2}, Lemma~\ref{lift} settles sufficiency when \eqref{witness}
fails. In the sequel we assume \eqref{witness}. We use no further factorization of $\ph$.

\subsection{The two half-axes}
For $\sigma=\pm1$ set
$$
P_b^\sigma(w)=\sum_{i+bj=n_b} F_{ij}\sigma^i w^j,\quad
N=\ord_0 P_m^+ .
$$
The relation
\begin{equation}\label{rotation}
P_b^-(w)=e^{i\pi n_b}P_b^+(e^{-i\pi b}w)
\end{equation}
follows term by term. In particular degrees, orders at zero and multiplicities of complex roots agree. Real
roots need not correspond to real roots.

Let $L(u,y)$ be the initial $(1,m)$-homogeneous part of $\ph$, of weight $n_m$. The polynomial $P_m^+$ is
$L(1,c_*+w)$. Its degree is the largest vertical coordinate on the initial edge, strictly greater than $d$.
Since the shear increases the distance to $H>d$, no point of the sheared face on $i+mj=n_m$ can have $j\le d$.
Otherwise the segment joining it to the upper endpoint would contain $(d,d)$. Thus
\begin{equation}\label{N}
d<N,\quad mN\le n_m=(1+m)d,\quad \deg P_b^\sigma\le N\quad (b>m).
\end{equation}
For minimizing pairs $(i_\nu,j_\nu)$ at $b_1<b_2$, we have
$$
b_2(j_2-j_1)\le i_1-i_2\le b_1(j_2-j_1),
\quad j_2\le j_1.
$$
At $b_1=m$ choose the endpoint $(n_m-mN,N)$, with $n_m-mN<d<N$. Every successive compact edge decreases the
nonnegative integral vertical coordinate. Thus the boundary reaches a principal edge, a diagonal vertex or a
horizontal ray after finitely many steps. A supporting line through $(H,H)$ now gives
$$
H=\sup_{b\ge m}\frac{n_b}{1+b}\le\frac Q2 ,
$$
with the limit $b\to\infty$ for a horizontal ray. This proves \eqref{scale}.

\subsection{Stationary points with nonzero value}
Suppose the adapted principal face is a compact edge of parameter $a>m$. For either sign let $P=P_a^\sigma$,
$D=\deg P$, and let $c$ be a real stationary point with $P(c)\ne0$. Write $B=\ord_c(P-P(c))\ge2$.
\begin{lemma}\label{count}
Under \eqref{witness} one has $N\ge B+1$. Moreover, if $Q<12$, then $2B\le Q$.
\end{lemma}
\begin{proof}
Use the side $\sigma_0$ in \eqref{witness}. Write $\beta=q^{-1}\ord_t(g-\psi(\sigma_0 t^q))>m$. Set
$b=\min(\beta,a)$, $s=t^q$ and $\gamma=\lim_{t\downarrow0}s^{-b}(g(t)-\psi(\sigma_0s))$. Taylor expansion
gives, uniformly on compact $w$-intervals,
$$
s^{-n_b} F(\sigma_0 s,s^b w)\to P_b^{\sigma_0}(w),\quad
s^{b-n_b}\partial_v F(\sigma_0s,s^b w)\to(P_b^{\sigma_0})'(w).
$$
To verify both limits, write $F=T_L+R_L$, where $T_L$ is its ordinary Taylor polynomial of degree $L>n_b+1$.
Since $b>1$, on compact $w$-intervals
$$
\begin{aligned}
s^{-n_b}|R_L(\sigma_0s,s^b w)|&\la s^{L+1-n_b},\\
s^{-n_b}|\partial_w[R_L(\sigma_0s,s^b w)]|&\la s^{L+b-n_b}.
\end{aligned}
$$
In $s^{-n_b}T_L$ every term off the supporting face contains a positive power of $s$. We may therefore
evaluate the limits at $w_s=s^{-b}(g(t)-\psi(\sigma_0s))\to\gamma$, including $\beta=\infty$. For any $A>0$,
the two flat functions in \eqref{witness} are $O(t^{qA})$. Choosing $A>n_b$ gives
$$
\begin{aligned}
P_b^{\sigma_0}(\gamma)&=\lim_{s\downarrow0}s^{-n_b}\ph(\sigma_0s,g(t))=0,\\
(P_b^{\sigma_0})'(\gamma)&=\lim_{s\downarrow0}s^{b-n_b}
\partial_y\ph(\sigma_0s,g(t))=0.
\end{aligned}
$$
If $\beta<a$, then $\gamma\ne0$. Set $r=\ord_0 P_b^{\sigma_0}$. The quotient $w^{-r}P_b^{\sigma_0}$ has a
double or higher root at $\gamma$. By monotonicity of the supporting heights and \eqref{rotation}, $B\le D\le
r\le\deg P_b^{\sigma_0}-2\le N-2$. If $\beta\ge a$, then $b=a$. By \eqref{rotation}, $P$ has a multiple root
$\zeta\in\mathbb C$. Since $P(c)\ne0$, the two zeros $\zeta,c$ of $P'$ are distinct. Hence
$$
N-1\ge D-1=\deg P'\ge\ord_cP'+\ord_\zeta P'\ge (B-1)+1=B.
$$
This proves the first assertion without requiring two real roots.

Suppose now that $Q<12$ but $B>Q/2$. Then $d<5$, and
$$
\frac{m(B+1)}{m+1}\le d<B-1,\quad B+1\le N<5(1+1/m).
$$
The first inequality implies $m(B+1)<(m+1)(B-1)$, or $B>2m+1$. In particular $2m+3\le B+1\le N<5+5/m$. For
$m\ge3$ this is impossible. For $m=2$ it gives $7\le B+1\le N<15/2$, hence $(m,B,N)=(2,6,7)$. This excludes
$\beta<a$, and $D=7$.

Write $a$ in lowest terms with denominator $s$. The powers of $P$ agree modulo $s$. If $c=0$, both $6$ and $7$
occur, so $s=1$. If $c\ne0$, for $\omega=e^{2\pi i/s}$,
$$
P'(\omega w)=\omega^{D-1}P'(w),\quad
6=\deg P'\ge\sum_{j=0}^{s-1}\ord_{\omega^jc} P'=5s .
$$
Again $s=1$. Thus $a\ge3$, $n_a\ge7a$, and \eqref{scale} gives $Q/2\ge(3+n_a)/(1+a)\ge(3+7a)/(1+a)\ge6$, a
contradiction.
\end{proof}

For completeness, consider a real zero $c$ of $P_a^\sigma$ of multiplicity $B$ on a compact principal edge. We
give the bound $B\le H$ of the adapted-coordinate criterion \cite[Corollaries 4.3 and 5.2]{adapt} directly.
For $c=0$, $B$ is the lower vertical coordinate of the edge. For $c\ne0$ and $a$ of reduced denominator
$s\ge2$, any two powers $j,j'$ in the polynomial satisfy $a(j-j')\in\Z$. All $s$ rotations of $c$ by $s$th
roots of unity therefore have multiplicity $B$, and $sB\le D\le n_a/a=(1+1/a)H<2H$. For integral $a$ we can
make the smooth shear $v=v'+c(\sigma u)^a$. On $u=\sigma$ the face polynomial becomes $P_a^\sigma(w+c)$. No
term of higher weight can enter this face. If $B>H$, every point on the transformed supporting face would have
second coordinate greater than $H$. Thus $(H,H)$ would leave the polyhedron, and the unchanged supporting line
would force a strictly larger Newton distance, contrary to adaptedness.
\section{Uniform estimates at the two endpoints}\label{sec:endpoints}
We first treat multiplicity $n\ge3$ by combining transverse oscillation and planar curvature. The case $n=2$
requires control of pairs of points on the graph.

\subsection{Curved strips of multiplicity at least three}\label{strips}
\begin{proposition}\label{strip}
Let $I$ be a compact interval, $b>0$ and $A$ smooth with $|A''|\ge c_0>0$ on $I$. On $D=\{u\in I,\ |y-A(u)|\le
b\}$ suppose that a real smooth $P$ satisfies
$$
\partial_y^{n-1}P(u,A(u))=0,\quad 0<c_1\le|\partial_y^nP(u,y)|,\quad n\ge3 .
$$
Then $\norm{E_{P,D}f}_{2n}\la\norm f_2$, uniformly for fixed $n,c_0,c_1$ and bounded $|I|$.
\end{proposition}

\begin{proof}
Write $v=y-A(u)$, $\Phi(u,v)=P(u,A(u)+v)$ and $g(u,v)=f(u,A(u)+v)$. For $\delta=b2^{-j}$, $j\ge0$, set
$J_\delta=\{\delta/2<|v|\le\delta\}$ and $g_\delta=g\ind_{J_\delta}(v)$. Define
$$
\begin{aligned}
V_\delta(u,z,t)&=\int_{J_\delta} e^{i(zv+t\Phi(u,v))}g(u,v)\dd v,\\
F_\delta(x,z,t)&=\int_I e^{i(xu+zA(u))}V_\delta(u,z,t)\dd u.
\end{aligned}
$$
We will show that for finite $q,r,s>2$ with
\begin{equation}\label{admissible}
\frac2q=\frac{1-2/r}{n-1},\quad \frac2r+\frac1s\le\frac12,
\end{equation}
one has
\begin{equation}\label{mixed}
\norm{F_\delta}_{L^q_t L^r_z L^s_x}\la
\delta^{1/r-1/q}\norm{g_\delta}_2 .
\end{equation}
The innermost norm is taken first. Constants here may depend on the exponents.

\smallskip\noindent\emph{Transverse oscillation.}
For fixed $u$ the kernel of the transverse extension operator composed with its adjoint at time difference
$\tau$ is $K_\tau(z)=\int_{J_\delta} e^{i(zv+\tau\Phi(u,v))}\dd v$. For fixed $u$, $\partial_v^n\Phi$ has
constant sign on the whole fiber. Using the vanishing at the center as in \cite[Section 2]{LWW}, we have for
$v\in J_\delta$
$$
\begin{aligned}
|\partial_v^{n-1}\Phi(u,v)|
&=|v|\left|\int_0^1\partial_v^n\Phi(u,\theta v)\,d\theta\right|\\
&\ge c_1|v|\ge c_1\delta/2 .
\end{aligned}
$$
Van der Corput of order $n-1\ge2$ on each half and Plancherel give
$$
\norm{K_\tau}_\infty\la(\delta|\tau|)^{-1/(n-1)},\quad
\widehat K_\tau(v)=2\pi\ind_{J_\delta}(v)e^{i\tau\Phi(u,v)},\quad
\norm{K_\tau*h}_2\le2\pi\norm h_2.
$$
Interpolation with weight $2/r$ gives
$$
\norm{K_\tau*h}_{L^r_z}
\la (\delta|\tau|)^{-(1-2/r)/(n-1)}\norm h_{L^{r'}_z}
=(\delta|\tau|)^{-2/q}\norm h_{L^{r'}_z}.
$$
For the transverse operator $T$ at this $u$, apply Minkowski in $z$ and then one-dimensional fractional
integration of order $1-2/q$ in time. Since $1/q=1/q'-(1-2/q)$ and $q>2$, we find
$$
\begin{aligned}
\norm{TT^*h}_{L^q_tL^r_z}
&\la\delta^{-2/q}\left\|\int |t-t'|^{-2/q}\norm{h(\cdot,t')}_{r'}\,dt'
\right\|_{L^q_t}\\
&\la\delta^{-2/q}\norm h_{L^{q'}_tL^{r'}_z}.
\end{aligned}
$$
Since $\norm{T^*h}_2^2=\langle TT^*h,h\rangle$, duality at fixed $u$ and Minkowski for $q,r\ge2$ yield
\begin{equation}\label{trans}
\norm{V_\delta}_{L^q_tL^r_zL^2_u}
\le \norm{V_\delta}_{L^2_uL^q_tL^r_z}
\la\delta^{-1/q}\norm{g_\delta}_2.
\end{equation}

\smallskip\noindent\emph{Planar curvature.}
The planar extension $Sh(x,z)=\int_I e^{i(xu+zA(u))}h(u)\dd u$ obeys
\begin{equation}\label{planar}
\norm{Sh}_{L^r_zL^s_x}\la\norm h_2.
\end{equation}
Indeed $r>4$ by \eqref{admissible}. Set $1/s_0=1/2-2/r$. The $SS^*$ kernel at separation $z-z'$ has
$L^\infty_x$ bound $C|z-z'|^{-1/2}$ by van der Corput. Its convolution norm on $L^2_x$ is bounded by
Plancherel. Interpolating with weight $2/s_0$ on the latter estimate and using fractional integration gives
$$
\begin{aligned}
\norm{SS^*h(\cdot,z)}_{s_0}
&\la\int |z-z'|^{-(1-2/s_0)/2}\norm{h(\cdot,z')}_{s_0'}\,dz',\\
\norm{SS^*h}_{L^r_zL^{s_0}_x}
&\la\norm h_{L^{r'}_z L^{s_0'}_x},
\quad \frac{1-2/s_0}{2}=\frac2r.
\end{aligned}
$$
Duality now gives \eqref{planar} at $s_0$. Bernstein's inequality on the fixed $x$-frequency interval gives it
for $s\ge s_0$. Both $TT^*$ arguments apply first to smooth compactly supported output tests.

\smallskip\noindent\emph{Reproduction in the transverse frequency.}
Choose $\eta\in\mathcal S(\R)$ with $\widehat\eta=1$ on $[-1,1]$. Then
$$
\eta_\delta(z)=\delta\eta(\delta z),\quad
\operatorname{supp}\mathcal F_z V_\delta\subset[-\delta,\delta],\quad
V_\delta=\eta_\delta*_z V_\delta .
$$
Keeping $e^{izA(u)}$ inside $S$, we obtain by Fubini
$$
F_\delta(x,z,t)=\int_\R \eta_\delta(z-w)S[V_\delta(\cdot,w,t)](x,z)\dd w .
$$
Absolute integrability follows from $\norm g_1\norm\eta_1<\infty$. By H\"older with measure
$|\eta_\delta(z-w)|\dd w$ and \eqref{planar},
$$
\begin{aligned}
\norm{F_\delta(\cdot,\cdot,t)}_{L^r_zL^s_x}^r
&\la\iint |\eta_\delta(z-w)|\,
\norm{S[V_\delta(\cdot,w,t)](\cdot,z)}_{L^s_x}^r\dd z\dd w\\
&\la\delta\int \norm{V_\delta(\cdot,w,t)}_{L^2_u}^r\dd w .
\end{aligned}
$$
Here we used $\norm{\eta_\delta}_\infty\la\delta$ before integrating in $z$. Taking the $r$th root and then
the time norm proves \eqref{mixed} by \eqref{trans}.

\smallskip\noindent\emph{Summation of the shells.}
Set $\alpha=1/(2n)$ and choose $0<\epsilon<\min\{\alpha/2,1/4-\alpha\}$. Use the two triples given by
$$
\frac1{r_\pm}=\alpha\pm\epsilon,\quad
\frac1{s_\pm}=\alpha\mp2\epsilon,\quad
\frac1{q_\pm}=\alpha\mp\frac{\epsilon}{n-1}.
$$
For either choice of signs,
$$
\begin{aligned}
2/r_\pm+1/s_\pm&=3/(2n)\le1/2,\\
(1-2/r_\pm)/(n-1)&=2\alpha\mp2\epsilon/(n-1)=2/q_\pm,\\
1/r_\pm-1/q_\pm&=\pm n\epsilon/(n-1).
\end{aligned}
$$
For $n=3$ the first inequality is an equality, but $r_\pm>4$ and $q_\pm>2$ still hold. In each variable the
two reciprocal exponents sum to $1/n$. For $\delta\le\Delta$ use the plus triple on the smaller shell and the
minus triple on the larger one. H\"older in $x,z,t$ gives $\norm{F_\delta F_\Delta}_{n} \la
(\delta/\Delta)^{n\epsilon/(n-1)}\norm{g_\delta}_2\norm{g_\Delta}_2$. For a finite index set $J$ extend
$a_j=\norm{g_{b2^{-j}}}_2$ by zero outside $J$. Set $K_l=2^{-|l|n\epsilon/(n-1)}$. Discrete Young gives
$$
\left\|\sum_j F_{b2^{-j}}\right\|_{2n}^2
\la \sum_{j,k} K_{j-k}a_ja_k
\le \norm K_{\ell^1}\norm a_{\ell^2}^2
\le \norm K_{\ell^1}\norm g_2^2 .
$$
For finite $b$, $g\in L^1$. Exhausting the shells gives
$$
\left|E_{P,D}f-\sum_{j=0}^kF_{b2^{-j}}\right|
\le\iint_{|v|\le b2^{-k-1}} |g(u,v)|\dd u\dd v\longrightarrow0 .
$$
Fatou proves the bound uniformly in $b$.
\end{proof}

\subsection{The squared parabolic root}\label{parabolic}

\begin{proposition}\label{square}
On $\Omega=(-3,3)\times(-10,10)$ let $P(u,y)=(y-u^2)^2+H(u,y)$ with $\norm H_{C^4(\Omega)}\le\eta_0$ for a
sufficiently small absolute constant $\eta_0$. On $D=\{|u|\le1,\ |y-u^2|\le1/2\}$ one has
$$
\norm{E_{P,D}f}_{14/3}\la\norm f_2
$$
with an absolute constant.
\end{proposition}

Write $p=(u,y)$, $\Gamma(p)=(u,y,P(p))$, $\Sigma(p,p')=\Gamma(p)+\Gamma(p')$ and $v(p)=P_y(p)/2$. The slope
map $(u,y)\mapsto(u,v)$ has Jacobian between $3/4$ and $5/4$. We recall the geometric input of \cite[Lemma
3.2]{LWW} in graph coordinates.

\begin{lemma}\label{weight}
The pushforward by $\Sigma$ of $|u-u'|\dd p\dd p'$ on $D^2$ has a uniformly bounded density on $\R^3$.
\end{lemma}
\begin{proof}
At fixed $u+u'=2a$, $y+y'=2c$ the change of variables
$$
p=(a+h,c+l),\quad p'=(a-h,c-l),\quad
|u-u'|\dd p\dd p'=2|h|\dd(2a)\dd(2c)\dd h\dd l
$$
gives $|a|,|h|\le1$, $|c|,|l|\le3/2$. Enlarge to $|l|\le4$ since $|a\pm h|\le2$, $|c\pm l|\le11/2$. The last
coordinate $G(h,l)=P(a+h,c+l)+P(a-h,c-l)$ is within $O(\eta_0)$ in $C^4$ of $2(c-a^2-h^2)^2+2(l-2ah)^2$. In
particular $G_{ll}\ge3$ and $G_l(h,\cdot)$ has a unique zero $\tau(h)$ between $2ah-1$ and $2ah+1$. Symmetry
makes $\tau$ odd. For $G$ without the perturbation the minimizer is $\tau_0=2ah$. The mean value theorem gives
$|\tau-\tau_0|\la\eta_0$. On the graph $l=\tau(h)$ successive implicit derivatives satisfy
$$
\begin{aligned}
G_{ll}\tau'&=-G_{hl},\\
G_{ll}\tau''&=-G_{hhl}-2G_{hll}\tau'-G_{lll}(\tau')^2 .
\end{aligned}
$$
One more differentiation gives
$$
\begin{aligned}
-G_{ll}\tau'''={}&G_{hhhl}+3G_{hhll}\tau'+3G_{hlll}(\tau')^2+
G_{llll}(\tau')^3\\
&+3(G_{hll}+G_{lll}\tau')\tau''.
\end{aligned}
$$
Comparison with the unperturbed identities gives $\norm{\tau-2ah}_{C^3}\la\eta_0$. The function
$F(h)=G(h,\tau(h))$ is even, and $F'=G_h(h,\tau(h))$ gives
$$
F^{(4)}(h)=\frac{d^4}{dh^4}\left[2(c-a^2-h^2)^2\right]+O(\eta_0)
=48+O(\eta_0)\ge24.
$$

For $0\le w\le1$ set $K(w)=F(\sqrt w)$. Evenness and Taylor's formula give $K\in C^2$. For $h=\sqrt w>0$ we
have
$$
K''(w)=\frac{hF''(h)-F'(h)}{4h^3}
=\frac{1}{4h^3}\int_0^h sF'''(s)\dd s\ge2 ,
$$
since $F'''(s)\ge24s$ for $s\ge0$ by $F'''(0)=0$ and the fourth derivative bound. The right hand limit at zero
equals $F^{(4)}(0)/12$. On either branch through a regular point $G(h,l)=b>F(h)$ we have
$$
|G_l(h,l)|^2
=\int_{\tau(h)}^l 2G_l(h,r)G_{ll}(h,r)\,dr
\ge6\int_{\tau(h)}^l G_l(h,r)\,dr=6(b-F(h)).
$$
The left branch reverses both signs. Omitting the null critical graph, change $l$ to $b$ on each branch and
$h$ to $w=h^2$ on each half-axis. Since $|dw|=2|h|\,|dh|$, the density is bounded by a constant times
$$
\int_{\{0\le w\le1:K(w)<b\}} \frac{dw}{\sqrt{b-K(w)}} \le \pi .
$$
Indeed, if the closure of the sublevel interval is $[\alpha,\beta]$, set $L(w)=b-K(w)-(w-\alpha)(\beta-w)$.
Then $L''=2-K''\le0$ and $L(\alpha),L(\beta)\ge0$, even when the interval is cut off by $[0,1]$. Thus $L\ge0$.
For $\alpha<\beta$,
$$
\begin{aligned}
\int_\alpha^\beta\frac{dw}{\sqrt{b-K(w)}}
&\le\int_\alpha^\beta\frac{dw}{\sqrt{(w-\alpha)(\beta-w)}}\\
&=2\int_0^{\pi/2}d\theta=\pi,
\quad w=\alpha+(\beta-\alpha)\sin^2\theta .
\end{aligned}
$$
Empty or singleton intervals contribute zero. Testing against nonnegative functions justifies the enlargements
and the density bound.
\end{proof}

\subsection{Pair decomposition and the strong endpoint}
\begin{proof}[Proof of Proposition~\ref{square}]
For $j\in\Z$ set $\delta_j=2^{-j}$ and
$$
B_j=\left\{(p,p')\in D^2:
\delta_j/2<\max\left\{|u-u'|,\,|v(p)-v(p')|^{1/2}\right\}\le\delta_j\right\}.
$$
The $B_j$ partition $D^2$ off the diagonal. Let $\mu_j$ be the pushforward of $\ind_{B_j}\dd p\dd p'$ by
$\Sigma$. We first claim
\begin{equation}\label{density}
\norm{d\mu_j/d\zeta}_\infty\la\delta_j^{-1}.
\end{equation}
On $|u-u'|>\delta_j/2$ the measure is bounded by $2/\delta_j$ times the weighted measure of
Lemma~\ref{weight}. On the remainder of $B_j$, $|v(p)-v(p')|>\delta_j^2/4$. Fix $\zeta_1,\zeta_2$ and set
$p'=(\zeta_1-u,\zeta_2-y)$ and $H_u(y)=P(p)+P(p')$. Then
$$
\begin{aligned}
|H_u'(y)|&=2|v(p)-v(p')|>\delta_j^2/2,\\
H_u''(y)&=P_{yy}(p)+P_{yy}(p')\ge3 .
\end{aligned}
$$
Convexity gives at most two inverse branches. Since $|2u-\zeta_1|\le\delta_j/2$,
$$
u\in I_j(\zeta_1)=
\left[\frac{\zeta_1}2-\frac{\delta_j}4,\frac{\zeta_1}2+\frac{\delta_j}4\right].
$$
Changing $y$ to $H_u(y)$ bounds this part of the density by
$$
\int_{I_j(\zeta_1)}
\sum_{\substack{H_u(y)=\zeta_3\\(p,p')\in B_j}}
\frac{1}{|H_u'(y)|}\,du
\le |I_j(\zeta_1)|\cdot 2\cdot\frac{2}{\delta_j^2}
=\frac{2}{\delta_j}.
$$
Adding the weighted estimate for $|u-u'|>\delta_j/2$ gives \eqref{density}.

We keep the whole set $B_j$ in one integral. Normalize $\norm f_2=1$ and set
$$
T_j(X)=\iint_{B_j}e^{iX\cdot\Sigma(p,p')}f(p)f(p')\dd p\dd p',
\quad a_j=\iint_{B_j}|f(p)f(p')|^2\dd p\dd p' .
$$
Then $\sum_j a_j=1$ and $(E_{P,D}f)^2=\sum_jT_j$ with uniform absolute convergence by integrability. We have
\begin{equation}\label{pair}
\norm{T_j}_2\la 2^{j/2}\sqrt{a_j},\quad
\norm{T_j}_\infty\la 2^{-3j}.
\end{equation}
For the first inequality, take a smooth test function $h$. The pairing with the pushforward is bounded by
$$
\begin{aligned}
\left|\iint_{B_j} h(\Sigma(p,p'))f(p)f(p')\dd p\dd p'\right|
&\le\sqrt{a_j}\norm h_{L^2(\mu_j)}\\
&\la\sqrt{a_j}\,\delta_j^{-1/2}\norm h_2 .
\end{aligned}
$$
Apply Plancherel. For the second inequality, at fixed $p$ the section in $(u',v(p'))$ lies in a rectangle with
side lengths $2\delta_j,2\delta_j^2$. Since the slope Jacobian is bounded below, symmetry gives
$$
\begin{aligned}
|T_j(X)|&\le\frac12\iint_{B_j}(|f(p)|^2+|f(p')|^2)\dd p\dd p'\\
&\la\delta_j^3\norm f_2^2 .
\end{aligned}
$$

Set $T=\sum_jT_j$, $\lambda_l=2^{-3l}$. Choose $C$ large and fixed so that
$$
\sum_{j>l+C}\norm{T_j}_\infty\la
\frac{2^{-3(l+C+1)}}{1-2^{-3}}\le c_0\lambda_l
$$
with $c_0$ small enough to make the left side at most $\lambda_l/2$. Chebyshev and \eqref{pair} give
$$
|\{|T|>\lambda_l\}|\la\lambda_l^{-2}
\left(\sum_{j\le l+C} 2^{j/2}\sqrt{a_j}\right)^2 .
$$
Only finitely many negative indices contribute. Since $\lambda_{l-1}=8\lambda_l$ and
$\lambda_l^{7/3-2}=2^{-l}$, the layer cake formula gives
$$
\begin{aligned}
\norm T_{7/3}^{7/3}&=\frac73\sum_l\int_{\lambda_l}^{\lambda_{l-1}}
s^{4/3}|\{|T|>s\}|\dd s\\
&\la\sum_{l\in\Z}\lambda_l^{7/3}|\{|T|>\lambda_l\}|\\
&\la\sum_{l\in\Z}\left(\sum_{j\le l+C}2^{(j-l)/2}\sqrt{a_j}\right)^2
\la\sum_j a_j=1.
\end{aligned}
$$
The last step uses Young with kernel $2^{-h/2}\ind_{\{h\ge-C\}}\in\ell^1(\Z)$. Thus
$\norm{E_{P,D}f}_{14/3}^2=\norm T_{7/3}\la1$.
\end{proof}
\section{The initial annulus}\label{outer}
We record the outer estimate to make explicit that it uses only the initial polynomial and smooth convergence.
It corresponds to the reduction in \cite[Section 4]{IM1} and \cite[Proposition 4.3]{Palle}.

\subsection{Scaling and summation}
Set $\lambda=2^{-j}$, $j$ a large positive integer. Under $u=\lambda U$, $y=\lambda^mY$, the normalized phase
$L_\lambda(U,Y)=\lambda^{-n_m}\ph(\lambda U,\lambda^m Y)$ converges to $L$ in every fixed $C^r$ norm on
compact sets. Indeed, expand to ordinary order $L_0>n_m+r$. For $a+b\le r$, the chain rule bounds the
normalized differentiated remainder by $C\lambda^{a+mb-n_m}\lambda^{L_0+1-a-b} \le C\lambda^{L_0+1-n_m}$. All
terms above the initial face in the finite Taylor polynomial carry a positive power of $\lambda$. On the
compact annulus $1\le\max(|U|,|Y|^{1/m})\le2$ we prove a uniform $L^2\to L^{2+2d}$ bound off any fixed
neighborhood $|Y-c_*U^m|<\eta |U|^m$ of the principal root. For $d<2$ we prove this bound on the whole
annulus. We always allow a patch to be replaced by a measurable subset by extending the data by zero. A finite
cover can thus be used without differentiating the data.

For $Q\ge2+2d$, interpolate with $L^\infty$. With $D_\lambda$ now denoting the dilate of a normalized patch
$D$ and $g=\lambda^{(1+m)/2}f(\lambda U,\lambda^mY)$,
$$
\begin{aligned}
\norm g_2&=\norm f_2,\\
E_{\ph,D_\lambda}f(x,z,t)&=
\lambda^{(1+m)/2} E_{L_\lambda,D}g(\lambda x,\lambda^m z,\lambda^{n_m}t),\\
\norm{E_{\ph,D_\lambda}f}_Q&\la
\lambda^{(1+m)/2-(1+m+n_m)/Q}\norm f_2\le\norm f_2 .
\end{aligned}
$$
For finite sums with partial Fourier supports $|\xi|\sim2^{-j}$ in one variable and $2\le Q<\infty$ we use
\begin{equation}\label{LP}
\left\|\sum_j G_j\right\|_Q^2
\la\left\|\left(\sum_j|G_j|^2\right)^{1/2}\right\|_Q^2
\le\sum_j\norm{G_j}_Q^2.
\end{equation}
To see the first inequality, choose a real smooth cutoff $\chi$ supported away from zero on a compact set,
equal to one on a neighborhood of all rescaled bands. Write $P_j$ for the partial multiplier $\chi(2^j\xi)$.
For a Schwartz test function $h$, the support condition gives
$$
\begin{aligned}
\left|\left\langle\sum_jG_j,h\right\rangle\right|
&=\left|\sum_j\langle G_j,P_jh\rangle\right|\\
&\le\left\|\left(\sum_j|G_j|^2\right)^{1/2}\right\|_Q
\left\|\left(\sum_j|P_jh|^2\right)^{1/2}\right\|_{Q'} .
\end{aligned}
$$
The last factor is bounded by $C\norm h_{Q'}$ by the one-dimensional Littlewood--Paley inequality on slices
and Fubini, since $1<Q'\le2$. The second inequality of \eqref{LP} is the triangle inequality in $L^{Q/2}$. The
constants are unchanged for subsequences or a common dilation of all bands, by inserting zeros or rescaling
the distinguished variable.

Use disjoint half-open annuli. For their two pieces, testing against Schwartz functions gives
$$
\begin{aligned}
|u|\ge\lambda&\ \Longrightarrow\
\operatorname{supp}\mathcal F_x(E_{\ph,D_\lambda}f)\subset\{|\xi_x|\sim\lambda\},\\
|u|<\lambda&\ \Longrightarrow\
\operatorname{supp}\mathcal F_z(E_{\ph,D_\lambda}f)\subset\{|\xi_z|\sim\lambda^m\},
\end{aligned}
$$
where the data are restricted to the indicated piece. Apply \eqref{LP} in $x$ and $z$, respectively.

\subsection{Oscillatory criterion}
For a fixed smooth cutoff $\chi$ equal to one on a smaller patch, it suffices to show that for some
$\tau\ge1/d$,
\begin{equation}\label{disp}
\left|\iint e^{i(xU+zY+tL_\lambda(U,Y))}|\chi(U,Y)|^2\dd U\dd Y\right|
\la |t|^{-\tau},\quad |t|\ge1 .
\end{equation}
The bound extends to $0<|t|<1$. Denote the kernel by $K_t$ and set $q=2+2/\tau$. Plancherel and interpolation
yield
$$
\norm{K_t*h}_2\la\norm h_2,\quad
\norm{K_t*h}_q\la |t|^{-\tau(1-2/q)}\norm h_{q'}=|t|^{-2/q}\norm h_{q'} .
$$
Fractional integration in time as in \eqref{trans} gives $L^2\to L^q$, and $q\le2+2d$. A nonzero directional
derivative of order $2\le r\le d$ thus suffices by van der Corput on a smaller rectangle \cite[Chapter
VIII]{Stein}.

\subsection{Linear height at least two}
Let $d\ge2$, $D_0=\deg L(1,\cdot)$ and $k_0=n_m-mD_0\le n_m-mN<d$. At $U=0$, $Y\ne0$ the leading term
$CU^{k_0}Y^{D_0}$ gives
$$
\begin{cases}
\partial_U^{k_0} L\ne0,& k_0\ge2,\\
L_{UY}\ne0,& k_0=1,\\
L_{YY}\ne0,& k_0=0
\end{cases}
\quad(D_0\ge N>d).
$$
Any nonzero Hessian gives a second directional derivative. If $U\ne0$ and $D^2L=0$, weighted homogeneity gives
$$
\binom{(n_m-1)L_U}{(n_m-m)L_Y}
=D^2 L\binom U{mY}=0,\quad n_m L=UL_U+mYL_Y=0 ,
$$
since $n_m>m$. Away from the principal root, $Y/U^m$ is a distinct zero of $L(1,\cdot)$ of multiplicity $r$
with $2\le r\le D_0-N\le n_m/m-N<d/m$. The $r$th derivative in $Y$ is therefore nonzero. The lower bounds
persist on fixed small patches for all small $\lambda$. Compactness proves the assertion away from the root.

\subsection{Linear height below two}
Suppose $d<2$. The value and gradient vanish at zero, so the support lies in $i+j\ge2$ and $d\ge1$. Hence
$$
\begin{aligned}
2\le N\le D_0&\le(1+1/m)d<3,\\
0\le J=n_m-2m&=(1+m)d-2m<2.
\end{aligned}
$$
It follows that $N=D_0=2$ and $J\in\{0,1\}$. The root has full vertical multiplicity, giving $L=C
U^J(Y-c_*U^m)^2$. Fixed linear changes of $Y$ and the vertical coordinate reduce this to $U^J(Y-U^m)^2$ on a
comparable compact set away from the origin.

Near a point $(a,a^m)$ with $a\ne0$ set $B=m(m-1)a^{m-2}/2$ and use the affine normalization of \cite[Sections
4--5]{LWW}, $U=a+\ell s,\quad Y=a^m+ma^{m-1}\ell s+B\ell^2w$. For $|s|\le3$ the terms of order at least three
in $(a+\ell s)^m$ are $O_{C^4}(\ell^3)$, since this is a fixed polynomial. Thus on the enlarged rectangle of
Proposition~\ref{square},
$$
\begin{aligned}
Y-U^m&=B\ell^2(w-s^2)+O_{C^4}(\ell^3),\\
\frac{U^J(Y-U^m)^2}{a^JB^2\ell^4}
&=(1+\ell s/a)^J\left(w-s^2+O_{C^4}(\ell)\right)^2\\
&=(w-s^2)^2+O_{C^4}(\ell).
\end{aligned}
$$
Take $\ell$ small and fixed, then $\lambda$ small. Proposition~\ref{square} applies to the resulting
normalized phase on a neighborhood of $(s,w)=(0,0)$. All affine determinants here are fixed and nonzero. We
have $2+2d\ge 2+4m/(m+1)\ge14/3$.

Off the root, at $J=1,U=0$ the Hessian determinant equals $-4Y^2$. Stationary phase in two variables yields
\eqref{disp} with $\tau=1$, uniformly in the linear terms. Indeed the gradient map has a uniform local inverse
on an enlarged patch for nearby critical parameters. Outside that parameter neighborhood the gradient is
bounded away from zero on a smaller support, so integration by parts applies.

At the remaining points $L_{YY}\ne0$ and $L_Y\ne0$. Set $b=z/t$. Near the critical parameter
$b_0=-L_Y(U_0,Y_0)$ at the patch center, solve $\partial_Y L_\lambda(U,Y_\lambda)+b=0$ on a slightly enlarged
patch. Let $F_\lambda(U,b)=(L_\lambda+bY)|_{Y=Y_\lambda}$. Shrink the support so that outside a fixed interval
about $b_0$ one integration by parts in $Y$ gives $O(|t|^{-1})$. Inside, one-dimensional stationary phase
gives the $Y$ integral, with $e^{ixU}$ suppressed, as
$$
|t|^{-1/2}e^{it F_\lambda(U,b)}A_\lambda(U,b,\operatorname{sgn}t)+O(|t|^{-3/2}) .
$$
The leading amplitude is a constant of fixed modulus times $|\chi(U,Y_\lambda)|^2/|\partial_Y^2
L_\lambda(U,Y_\lambda)|^{1/2}$. It is uniformly $C^1$ in $U$, and the remainder is uniform by smooth
convergence and nondegeneracy on the larger patch. The critical value converges smoothly to
$$
F_0(U,b)=
\begin{cases}
bU^m-b^2/4,&J=0,\\
bU^m-b^2/(4U),&J=1 .
\end{cases}
$$
For $J=0$ we have $F_0^{(m)}=m!b\ne0$. For $J=1$,
$$
F_0''=bm(m-1)U^{m-2}-\frac{b^2}{2U^3}=0
\quad\Longrightarrow\quad F_0'''=bm(m-1)(m+1)U^{m-3}\ne0 .
$$
The bounds persist locally for $F_\lambda$. Van der Corput in $U$ yields \eqref{disp} with
$$
\tau=\begin{cases}
1/2+1/m=1/d+1/(2m),& J=0,\\
1/2+1/3>3/5\ge(m+1)/(2m+1)=1/d,&J=1 .
\end{cases}
$$
Consequently we need only treat $d\ge2$ and
\begin{equation}\label{inner}
|v|=|y-\psi(u)|\le\epsilon |u|^m ,
\end{equation}
for an arbitrarily small fixed $\epsilon>0$. Indeed $\psi(u)-c_*u^m=O(u^{m+1})$, so a sufficiently narrow
initial cone lies inside \eqref{inner} on a sufficiently small neighborhood.
\section{Three estimates on a normalized patch}\label{three}

Now $Q\ge6$. Reflect $u$ as needed, retaining the symbols $\psi,F$ and the appropriate $P_b^\sigma$ from
Section~\ref{geometry}. On a slight enlargement of $1\le U\le2$ in $(0,\infty)$,
$$
A_\lambda(U)=\lambda^{-m}\psi(\lambda U)
\longrightarrow c_*\sigma^m U^m\quad\text{in }C^\infty,\quad
\inf|A_\lambda''|\gtrsim1 .
$$

Consider the extension integral for a parametrization
\begin{equation}\label{normal}
(U,\ A_\lambda(U)+\delta W,\ G(U,W)),\quad
0<\delta\le1 ,
\end{equation}
with measure $dU\,dW$ on a bounded domain. We denote the integral by $\mathcal E g$. All assertions are local
on a fixed compact set in the parameters. In applications the domain is divided into finitely many patches
independent of the small scales.

\subsection{A transverse derivative bounded away from zero}\label{nonstationary}
Suppose $G$ is uniformly bounded in $C^2$, $|G_W|\ge c>0$, and $\delta$ is sufficiently small in terms of
these bounds and the curvature of $A_\lambda$. Then
\begin{equation}\label{nonstatbound}
\norm{\mathcal E g}_6\la\norm g_2 .
\end{equation}
To see this, replace $W$ by $s=G(U,W)$. At fixed $s$ the inverse satisfies
$$
W_U=-G_U/G_W,\quad
W_{UU}=-(G_{UU}+2G_{UW}W_U+G_{WW}W_U^2)/G_W .
$$
In particular $|W_s|=|G_W|^{-1}\sim1$ and $|W_U|+|W_{UU}|\la1$. Monotonicity on an enlarged patch gives a
bounded cover by uniform $(U,s)$ rectangles, with the data extended by zero. At fixed $s$,
$$
|\partial_U^2(A_\lambda+\delta W)|
\ge \inf|A_\lambda''|-\delta\sup|W_{UU}|
\ge\tfrac12\inf|A_\lambda''| .
$$
Let $S_s$ be extension on this planar curve. With $g_s(U)=g(U,W(U,s))/|G_W(U,W(U,s))|$, we have
$$
\int\norm{g_s}_2^2\,ds
=\iint |g(U,W)|^2|G_W(U,W)|^{-1}\,dU\,dW\le c^{-1}\norm g_2^2.
$$
By Bernstein in $t$ on the bounded $s$-interval, Plancherel, Minkowski and the diagonal $L^6$ case of
\eqref{planar},
$$
\norm{\mathcal E g}_6
\la\norm{\mathcal E g}_{L^6_{x,z}L^2_t}
\la \left(\int \norm{S_sg_s}_{L^6_{x,z}}^2\dd s\right)^{1/2}
\la\norm g_2.
$$
Here and below the $L^\infty$ estimate on bounded parameter sets also gives the bound for every larger output
exponent.

\subsection{A stationary point of bounded order}\label{narrow}
Suppose $B\ge2$ is an integer and $G,W_0$ are smooth with $|\partial_W^B G|\ge c>0$ on a strip $|W-W_0(U)|\le
C$. For $B\ge3$ suppose also that $\partial_W^{B-1}G(U,W_0(U))=0$. Assume $|\widetilde A''|\ge c_0>0$ for
$\widetilde A=A_\lambda+\delta W_0$. Then
\begin{equation}\label{narrowbound}
\norm{\mathcal E g}_{Q}\la\norm g_2
\quad (Q\ge\max\{6,2B\}).
\end{equation}
The constant is independent of $\delta$. In graph coordinates $Y=A_\lambda(U)+\delta W$ set $\widetilde
P(U,Y)=\delta^B G\left(U,(Y-A_\lambda(U))/\delta\right)$. Its $B$th derivative in $Y$ is $\partial_W^B G$. On
$|Y-\widetilde A(U)|\le C\delta$, the graph extension satisfies
\begin{equation}\label{gain}
\norm{E_{\widetilde P}f}_{Q}\la\delta^{1/2-B/Q}\norm f_2 .
\end{equation}
For $B\ge3$ use Proposition~\ref{strip} at $2B$. Its constant is independent of the width. Interpolating with
the $L^\infty$ bound gives
$$
\norm{E_{\widetilde P}f}_Q
\la \norm f_2^{2B/Q}(\delta^{1/2}\norm f_2)^{1-2B/Q}
=\delta^{1/2-B/Q}\norm f_2 .
$$
For $B=2$ use the entire strip in \eqref{trans}. Van der Corput and interpolation give, for the transverse
kernel,
$$
\norm{K_\tau}_\infty\la|\tau|^{-1/2},\quad
\norm{K_\tau*h}_6\la|\tau|^{-1/3}\norm h_{6/5}.
$$
Thus the transverse $L^6_tL^6_zL^2_U$ estimate is uniform. Reproduction on $|Y-\widetilde A(U)|\le C\delta$
gives a factor $\delta^{1/6}$ by \eqref{mixed} and the planar $L^6$ bound. Interpolation gives
$$
\norm{E_{\widetilde P}f}_Q
\la (\delta^{1/6})^{6/Q}(\delta^{1/2})^{1-6/Q}\norm f_2
=\delta^{1/2-2/Q}\norm f_2 .
$$
This proves \eqref{gain}. Finally
$$
\mathcal E g(x,z,t)=\delta^{-1} E_{\widetilde P} f(x,z,t/\delta^B),
\quad f(U,Y)=g(U,(Y-A_\lambda(U))/\delta),\quad
\norm f_2=\delta^{1/2}\norm g_2.
$$
Combining with \eqref{gain} gives
$$
\norm{\mathcal E g}_Q=\delta^{-1+B/Q}\norm{E_{\widetilde P}f}_Q
\la\delta^{-1+B/Q}\delta^{1/2-B/Q}\delta^{1/2}\norm g_2=\norm g_2 ,
$$
independently of the lower tangential derivatives of $\widetilde P$.

\subsection{A curve with nonvanishing torsion}\label{torsion}
We give the form of the space curve estimate used in \cite[Remark 11.3]{IM1}, following the three-fold
convolution method for restriction to curves \cite{Drury}. Suppose $\gamma(s)=(s,\alpha(s),\beta(s))$ is
smooth on a bounded interval and for some $c>0$ satisfies $|\alpha''|\ge c,\quad |(\beta''/\alpha'')'|\ge c$.
Then
\begin{equation}\label{curve}
\left\|\int e^{iX\cdot\gamma(s)}h(s)\dd s\right\|_{12}
\la_c\norm h_2 .
\end{equation}
Write $R=\beta''/\alpha''$. On $s_1<s_2<s_3$, the Jacobian of the three-point sum has absolute value
$$
\left|\int_{s_1}^{s_2}\!\int_{s_2}^{s_3}
\alpha''(v)\alpha''(w)(R(w)-R(v))\dd w\dd v\right|
\gtrsim_c\prod_{i<j}|s_i-s_j|.
$$
Indeed, $\alpha''$ and $R'$ each have constant sign. The integrand has constant sign and modulus at least
$c^3(w-v)$, whose integral equals $c^3(s_2-s_1)(s_3-s_2)(s_3-s_1)/2$.

To prove injectivity on the ordered region, suppose two ordered triples $\mathbf s,\mathbf t$ give the same
sum. Set
$$
D(v)=\sum_{i=1}^3\operatorname{sgn}(t_i-s_i)
\ind_{(\min(s_i,t_i),\,\max(s_i,t_i))}(v).
$$
By the fundamental theorem of calculus,
$$
\int D(v)(1,\alpha'(v),\beta'(v))\,dv
=\sum_{i=1}^3\left(\gamma(t_i)-\gamma(s_i)\right)=0 .
$$
Oppositely oriented intervals are disjoint. Indeed for $i<j$, either $s_i<t_i<t_j<s_j$ or $t_i<s_i<s_j<t_j$ in
that case. If the triples differ, $D$ is nonzero on a set of positive measure and changes sign at most twice.
Let $v_1,v_2$ denote dividing points in the gaps where the sign changes, as needed. Write
$\beta'=H\circ\alpha'$ since $\alpha'$ is strictly monotone. Then
$$
H'(\alpha'(v))=R(v),\quad H''(\alpha'(v))=\frac{R'(v)}{\alpha''(v)}\ne0.
$$
For two sign changes let $L$ be the secant of $H$ through the abscissae $\alpha'(v_1),\alpha'(v_2)$. According
to the number of sign changes, choose
$$
A(v)=\pm\begin{cases}
1,&0,\\
\alpha'(v)-\alpha'(v_1),&1,\\
\beta'(v)-L(\alpha'(v)),&2 .
\end{cases}
$$
Strict convexity or concavity in the last case allows a sign with $AD>0$ almost everywhere on $\{D\ne0\}$.
This contradicts $\int AD=0$, proving injectivity.

Set $\nu=\gamma_\#(h\dd s)$ and $G_1=|h|^{4/3}$. Off the null diagonals the change of variables on ordered
triples with absolute Jacobian $\mathcal J$ gives
$$
\frac{d\nu^{*3}}{dX}\left(\sum_i\gamma(s_i)\right)
=\frac{6\prod_i h(s_i)}{\mathcal J(\mathbf s)},\quad s_1<s_2<s_3.
$$
Using absolute values first, the following finite integral justifies Hausdorff--Young,
$$
\norm{\widehat\nu}_{12}^{4}
\la \norm{\nu^{*3}}_{4/3}^{4/3}
\la_c \iiint \prod_{i=1}^3 G_1(s_i)
\prod_{i<j}|s_i-s_j|^{-1/3}\dd\mathbf s .
$$
The kernel is the geometric mean of the three kernels $|s_i-s_j|^{-1/2}|s_i-s_k|^{-1/2}$ with $i,j,k$
distinct. Bound it by their arithmetic mean. Each resulting integral is bounded by
$\norm{G_1}_{3/2}\norm{|\cdot|^{-1/2}*G_1}_6^2 \la \norm{G_1}_{3/2}^3=\norm h_2^4$ by fractional integration.
This proves \eqref{curve} with uniform constants.

\section{Finite decomposition and endpoint examples}\label{finite}
We finish Theorem~\ref{main} under \eqref{witness}, $d\ge2$ and \eqref{inner}. Write $P_b$ for the polynomial
on the chosen side. We follow the edge and transition regions of \cite[Section 9]{IM1}, stopping at the
adapted principal face.

\subsection{Choice of the regions}
Start at $b_0=m$ and list the parameters $b_1<\dots<b_s$ of successive compact edges with parameter greater
than $m$, stopping according to the following rules.
\begin{itemize}
\item For a compact principal edge include its parameter $a=b_s$ and stop there.
\item For a principal vertex include the incoming edge ending at $(H,H)$. For a principal horizontal
ray include the incoming edge ending at its left endpoint. If the endpoint was already reached at $m$, use
$s=0$.
\end{itemize}
Existence and finiteness follow from the point above the diagonal in \eqref{N}. At a principal vertex or ray
the last polynomial has order $H$ at zero. An edge before the compact principal edge, or any edge ending at or
above the diagonal in the second case, has lower vertical coordinate at least $H$.

On $\lambda=2^{-j}\le u<2\lambda$ and $2^{-k}\le |v|<2^{1-k}$ choose $M$ large and $\epsilon\le2^{-M-m}$ in
\eqref{inner}, so $k\ge mj+M$. Use
$$
\begin{aligned}
\text{transition }(b,b'):\quad&bj+M\le k\le b'j-M
&&\text{for adjacent parameters},\\
\text{window at }b>m:\quad&|k-bj|\le M
&&\Longrightarrow 2^{-M-b}\le |v|/u^b\le2^{M+1},\\
\text{terminal strip}:\quad&k\ge b_sj+M
&&\Longrightarrow |v|/u^{b_s}\le2^{1-M}.
\end{aligned}
$$
Assign ties once and ignore null sets. At a compact principal edge merge the last window with the strip, so
$v/u^a$ ranges in a compact interval containing zero. At a vertex or ray keep the strip separate. If $s=0$
only the strip remains. Choose $M$ first for the transitions and the strip at zero, then $j$ sufficiently
large for separated windows and the limits below.

\subsection{Windows and the terminal strip}
Fix the parameter $b$. In the variables $U=u/\lambda$, $W=v/\lambda^b$ the normalized parametrization is
\eqref{normal} with
$$
\delta=\lambda^{b-m},\quad G_\lambda(U,W)=\lambda^{-n_b}F(\lambda U,\lambda^b W)
\longrightarrow U^{n_b} P_b(W/U^b).
$$
Convergence holds in every fixed $C^r$ norm on compact sets by Taylor's formula. The ambient scaling factors
are $\lambda,\lambda^m,\lambda^{n_b}$ and the parameter Jacobian is $\lambda^{1+b}$. Thus a uniform $L^2\to
L^Q$ bound in the normalized variables costs only
\begin{equation}\label{edgepower}
\lambda^{(1+b)/2-(1+m+n_b)/Q}\le 1
\end{equation}
in the original variables. Consider a direction $W/U^b=c$ in the relevant compact interval.

For a terminal strip at a vertex or ray take only the center $c=0$ and cover the entire strip by its
neighborhood. In particular this is the only choice used when $b=m$, in which case $\ord_0 P_m=N\ge3$. In the
windows $b>m$, if $P_b'(c)\ne0$, then $\delta\to0$ and \eqref{nonstatbound} from
Subsection~\ref{nonstationary} applies.

If $P_b'(c)=0$, set $B=\ord_c(P_b-P_b(c))$. The polynomial is nonconstant since every compact edge has two
distinct vertical powers and the terminal order at a vertex or ray is positive. Set
$G_0(U,W)=U^{n_b}P_b(W/U^b)$ and $H_\lambda=\partial_W^{B-1}G_\lambda$. Then
$$
\begin{aligned}
H_0(U,cU^b)&=U^{n_b-b(B-1)}P_b^{(B-1)}(c)=0,\\
\partial_WH_0(U,cU^b)&=U^{n_b-bB}P_b^{(B)}(c)\ne0.
\end{aligned}
$$
On a fixed narrow strip $\inf|\partial_WH_\lambda|\gtrsim1$ and the fiber endpoints retain opposite signs. The
unique zero $W_\lambda(U)$ satisfies
$$
|W_\lambda(U)-cU^b|\le
\frac{|H_\lambda(U,cU^b)-H_0(U,cU^b)|}{\inf|\partial_WH_\lambda|}\to0
$$
uniformly, also when $b=m$ and $c=0$. The implicit function theorem and differentiation on the zero set give
$$
\begin{aligned}
W_\lambda'&=-H_{\lambda,U}/H_{\lambda,W},\\
W_\lambda''&=-\frac{H_{\lambda,UU}+2H_{\lambda,UW}W_\lambda'
+H_{\lambda,WW}(W_\lambda')^2}{H_{\lambda,W}} .
\end{aligned}
$$
Both derivatives converge uniformly. For $b>m$ we have $\delta\to0$, and for $b=m$ the only center in question
has $c=0$. In either case $\delta W_\lambda''\to0$, so $|(A_\lambda+\delta W_\lambda)''|$ stays bounded below.
Restrict to a slightly narrower strip and extend the data by zero. At a terminal vertex or ray choose $M$
large enough to include the entire final strip in this neighborhood.

It remains to justify $2B\le Q$ for \eqref{narrowbound}, or to provide an alternative estimate.
\begin{itemize}
\item On an edge ending at or above the diagonal and for $c\ne0$, let $r=\ord_0P_b\ge H$ and $D=\deg
P_b$. Counting zeros of $P_b'$ at zero and at $c$, we get $B\le D-r+1\le N-H+1\le d/m+1\le Q/2$. Indeed,
$b>m$, and \eqref{N} gives $N-H\le (1+1/m)d-H<d/m$ since $H>d$. On the terminal strip of a vertex or a ray,
$c=0$ gives $B=H\le Q/2$.
\item On a compact principal edge, at a zero one has $B\le H$ by adaptedness. At a nonzero critical
value with $Q<12$, use Lemma~\ref{count}.
\item At a nonzero critical value with $Q\ge12$ on the compact principal edge, write $w=W/U^a$. For
fixed $w$ near $c$, the normalized curve converges smoothly to $(U,\widetilde c_* U^m,P_a(w)U^{n_a})$, where
$\widetilde c_*$ is the nonzero leading coefficient on this side. We have $n_a\ge a\deg P_a>m$ and $|P_a(w)|$
bounded below. The ratio of the third to the second component of the acceleration is
$$
\frac{n_a(n_a-1)P_a(w)}{m(m-1)\widetilde c_*}U^{n_a-m}.
$$
Its derivative stays away from zero uniformly on the patch, and $C^3$ convergence preserves the two bounds
needed in \eqref{curve}. With $I_c$ a fixed bounded interval about $c$, Minkowski and Cauchy--Schwarz give
$$
\norm{\mathcal E g}_{12}
\la\int_{I_c}\norm{U^a g(U,U^aw)}_{L^2_U}\,dw
\la |I_c|^{1/2}\norm g_2 ,
$$
since the Jacobian $U^a$ is bounded above and below. Interpolation gives the desired $L^Q$ estimate.
\end{itemize}
Compactness supplies a finite cover for each window. Sum the restored estimates \eqref{edgepower} by
\eqref{LP} in $x$.

\subsection{The transitions}
For $b<b'$ consecutive in the list let $(J,K)$ be the shared vertex, so $K\ge H>0$ and $n_b=J+bK$,
$n_{b'}=J+b'K$. Set $u=2^{-j}U$, $v=2^{-k}W$. The parametrization \eqref{normal} now has
$\delta=2^{mj-k}\le2^{-M}$ and
$$
G_{jk}(U,W)=2^{Jj+Kk}F(2^{-j}U,2^{-k}W)
=F_{JK}U^JW^K+O_{C^2}(2^{-M}+2^{-j})
$$
on a fixed enlargement of $1\le U\le 2,\ 1\le |W|\le 2$ with both absolute values bounded away from zero.
Indeed a Taylor monomial $(i,r)\ne(J,K)$ has factor $2^{-E}$, where $E=(i-J)j+(r-K)k$. More precisely,
$$
\begin{aligned}
E&=(i+br-n_b)j+(r-K)(k-bj)\ge(r-K)M && (r>K),\\
E&=(i+b'r-n_{b'})j+(K-r)(b'j-k)\ge(K-r)M && (r<K).
\end{aligned}
$$
For $r=K$ the supporting inequality and $(i,r)\ne(J,K)$ give $i\ge J+1$, so $E\ge j$. For the Taylor remainder
$R_L$ of order $L>J+b'K+2$ and $p+q\le2$, the chain rule gives
$$
\begin{aligned}
2^{Jj+Kk}|\partial_U^p\partial_W^q[R_L(2^{-j}U,2^{-k}W)]|
&\la 2^{Jj+Kk-pj-qk}2^{-(L+1-p-q)j}\\
&\le 2^{-(L+1-J-b'K)j}.
\end{aligned}
$$
Here $j\le k\le b'j$. Thus the remainder estimate is uniform in both indices.

Since $|G_{jk}|,|\partial_WG_{jk}|\gtrsim1$, apply \eqref{nonstatbound} and interpolate. Set
$\theta=(k-bj)/((b'-b)j)$ and $\omega(b)=(1+m+n_b)/Q-(1+b)/2$. The restored factor is
$$
2^{-(j+k)/2+((1+m+J)j+Kk)/Q}
=2^{j[(1-\theta)\omega(b)+\theta\omega(b')]}\le1
$$
by \eqref{scale}. For the original outputs $T_{jk}$ we have $|u|\sim2^{-j},\quad |\ph|\sim2^{-Jj-Kk}$. Apply
\eqref{LP} in $x$ to the sums over $k$, then in $t$ at fixed $j$. After removal of the common dilation
$2^{-Jj}$ the indices $Kk$ are distinct since $K\ge1$. Disjointness of the data gives
$$
\left\|\sum_{j,k} T_{jk}\right\|_Q^2
\la\sum_j\left\|\sum_k T_{jk}\right\|_Q^2
\la\sum_{j,k}\norm{T_{jk}}_Q^2
\la\norm f_2^2.
$$
All syntheses can be made first for finite sums. On a bounded input domain the data are integrable, so
disjoint partial sums converge pointwise under extension. Fatou's lemma and the finite number of regions
finish the proof of Theorem~\ref{main}.
\subsection{Examples and limits of the argument}\label{examples}

Set $v=y-u^2$ and $e(u)=\exp(-1/u^2)$, extended by zero at $u=0$. In all the examples below the initial
polynomial is a nonzero multiple of $(y-u^2)^N$, so $d=2N/3$ by the linear change argument in
Corollary~\ref{model}. The shear by $u^2$ is adapted. For the compact principal edges this follows by
comparing the real root multiplicities with the diagonal distance. The remaining case has a horizontal
principal ray. All displayed flat terms leave the Newton diagrams unchanged.

\begin{example}[Real roots of the principal polynomial on just one side]
Set $\ph=(v^2-u^5)^2+e(u)$. Then
$$
P_{5/2}^\pm(w)=(w^2\mp1)^2,\quad
n_b=\min(4b,10),\quad
Q/2=\frac{3+10}{1+5/2}=\frac{26}{7}.
$$
Only the positive side has real double roots. The full phase satisfies $\ph\ge e(u)>0$ for $u\ne0$ on either
side.
\end{example}

\begin{example}[A transition ending in a horizontal ray]
Set $\ph=v^6(v-u^3)+e(u)$. The edge $(0,7)$ to $(3,6)$ ends above the diagonal, so $H=6$ and
$$
n_b=\min(7b,3+6b),\quad
\frac{3+n_b}{1+b}=
\begin{cases}
7-4/(1+b),&2\le b\le3,\\
6,& b\ge3.
\end{cases}
$$
At $b=3$, $c=0$ the scaling exponent vanishes and $Q=2B=12$. Any shear preserves the two distinct formal
branches $0,u^3$, excluding a single power times a unit. The lowest term $y^7$ excludes the two tangent lines
of Corollary~\ref{model} with $k>0$.
\end{example}

\begin{example}[The order bound at and above the curve exponent]
For $N=7,8$ set
$$
\ph=u^{3N}-Nu^3v^{N-1}+(N-1)v^N+e(u).
$$
Here $a=3$, $H=3N/4$, and $Q/2=(3+3N)/4$. On the positive side the principal polynomial satisfies
$$
P(w)=1-Nw^{N-1}+(N-1)w^N,\quad
P'(w)=N(N-1)w^{N-2}(w-1).
$$
It has a double root at $1$ with positive second derivative. Any correction of the formal branch $v=u^3$ by a
flat term has $v/u^3\to1$, where $P$ is locally nonnegative. Thus the positive flat term prevents the required
exact factorization. At $c=0$, $P(0)=1$ and $B=N-1$. For $N=7$ one has $2B=Q=12$. For $N=8$ one has
$2B=14>Q=27/2$. In the latter case the strip estimate \eqref{narrowbound} of Subsection~\ref{narrow} alone
does not reach the required exponent. Estimate \eqref{curve} in Subsection~\ref{torsion} supplies the missing
range.
\end{example}

\begin{example}[A transition with zero scaling exponent throughout]
Take $\ph=(v^2-u^5)^2(v^{13}+u^{39})+e(u)$. The vertices in the sheared coordinates are
$(0,17),(10,13),(49,0)$. There is a formal double root at $b=5/2$ on the positive side. At $b=3$,
$P_3^+=1+w^{13}$ and $H=49/4$. We have
$$
n_b=\min(17b,10+13b,49),\quad Q=26,\quad
\frac{3+n_b}{1+b}=13\quad(5/2\le b\le3).
$$
Every block in the transition from $5/2$ to $3$ has scaling exponent zero. Its partial frequencies have sizes
$2^{-j}$ and $2^{-10j-13k}$, as required by the two uses of \eqref{LP}.
\end{example}

\begin{remark}
Without a formal multiple root the conclusion $N\ge B+1$ can fail even below $Q=12$. For $\ph=v^6+u^{18}$ one
has $d=4$, $H=9/2$, $Q/2=21/4$ and $B=N=6$ at $c=0$. This analytic case is covered by the known theorem. It
explains why Lemma~\ref{lift} precedes the degree argument.
\end{remark}

\noindent\textbf{AI disclosure.} The author used ChatGPT and Codex to explore proof strategies and assist
in drafting and checking parts of the mathematical arguments. After reviewing and verifying the arguments
in the final manuscript, the author takes full responsibility for its contents.

\end{document}